\documentclass[11pt,reqno]{amsart}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
\fi
\usepackage{amsmath,amssymb,mathtools,booktabs,graphicx}
\usepackage[letterpaper,textwidth=6.04in,textheight=8.78in,
            hcentering,top=1.07in,headheight=14pt,headsep=17pt,footskip=24pt]{geometry}
\ifXeTeX
  \usepackage[mathrm=sym,mathit=sym,mathbf=sym,mathsf=sym,mathtt=sym]{unicode-math}
\fi
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{16,55,90}
\usepackage[unicode,colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 bookmarksopen=false,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={High differences of few-valued sequences and stability in a band of primes},
 pdfsubject={Discrete mathematics, additive combinatorics, and analytic number theory},
 pdfauthor={Changlong Du, Yu Peng, Quan Wang, Shunke Wang},
 pdfkeywords={finite differences, few-valued sequences, polynomial rigidity, integer filters, prime bands}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\allowdisplaybreaks[1]

\title[High differences of few-valued sequences]{High differences of few-valued sequences\\ and stability in a band of primes}
\author{Changlong Du}
\author{Yu Peng}
\author{Quan Wang}
\author{Shunke Wang}
\hypersetup{bookmarksdepth=2}
\date{}

\begin{document}
\ifXeTeX\renewcommand{\setminus}{\mathbin{\backslash}}\fi
\begin{abstract}
How many distinct values can a polynomial of degree below a fixed fraction
of the length take on an integer interval? A prime-cluster rank argument
excludes every nonconstant example with
$o(N^{1/4}/\sqrt{\log N})$ values. For bounded sequences whose high
differences are exponentially small on the $N\log N$ scale, we distinguish
two conclusions. Small oscillation on the whole interval depends on the
decay rate. A power saving for successive differences is available for
fewer than $N^{1/162}$ values with a fixed exponent gap, for every fixed
positive decay rate. We describe how these estimates apply to a specified
divisor-sum inequality, and where a binary counterexample limits the
range of that application.
\end{abstract}
\maketitle
\markboth{C. Du, Y. Peng, Q. Wang, and S. Wang}{High differences of few-valued sequences}

\begingroup
\hypersetup{linkcolor=black}
\linespread{1.22}\selectfont
\tableofcontents
\endgroup
\clearpage

\section{Three questions on an integer interval}

Write $E y_i=y_{i+1}$ and $\Delta=E-1$, always restricting a difference
to its valid starting positions. Fix $0<\delta<1$, put
$m=\lfloor(1-\delta)N\rfloor$, and set
\[
 K=\#\{y_0,\ldots,y_N\},\quad
 V(y)=\max_{0\le i,j\le N}|y_i-y_j|,\quad
 A(y)=\max_{0\le i<N}|y_{i+1}-y_i|.
\]
A palette is the set of distinct values. Its entries may be arbitrarily
close and may be chosen after the labelling of the interval. All logarithms
are natural unless a base is displayed.

\begin{theorem}[Exact rigidity]\label{thm:exact}
Suppose $P\in\mathbb C[z]$, $\deg P<m$, and $y_i=P(i)$ for $0\le i\le N$.
If $K=o(N^{1/4}/\sqrt{\log N})$ as $N\to\infty$, then $P$ is constant
for all sufficiently large $N$.
\end{theorem}

For the two stability questions fix $c>0$, $a>0$ and suppose
\begin{equation}\label{eq:hyp}
 \max_i |y_i|\le 1,\qquad K\le N^a,\qquad
 \max_{0\le i\le N-m}|\Delta^m y_i|\le \exp(-cN\log N).
\end{equation}

\begin{theorem}[Two forms of stability]\label{thm:approx}
Under \eqref{eq:hyp}, the following estimates hold uniformly in $y$.
\begin{enumerate}
\item If $a<\min\{1/28,c/(1-\delta)\}$, then $V(y)=o(1)$.
\item If $a<1/162$, there is $b=b(a,c,\delta)>0$ with
$A(y)\ll_{a,c,\delta} N^{-b}$.
\end{enumerate}
\end{theorem}

The first assertion addresses the whole table. The second allows slow
drift through the palette. For example, if $c/(1-\delta)<a\le1$, let
$K_0=\lfloor N^a\rfloor$ and $y_j=\cos(\pi j/(K_0-1))$. Reflection and
periodicity give exactly $K_0$ values and $V(y)=2$, while
\[
 \|\Delta^m y\|_\infty\le
 \left(2\sin\frac{\pi}{2(K_0-1)}\right)^m
 \le \exp\{-a(1-\delta)N\log N+O(N)\}.
\]
Here $A(y)\ll K_0^{-1}$. For $a>1$, use $2j/N-1$ with $N+1$ values
and identically zero $m$th difference. These tests concern the single
difference condition \eqref{eq:hyp} \cite{s224cosine,s224power}. The
endpoint $a=c/(1-\delta)\le1$ is left open.

We give the exact argument in detail. The stability and arithmetic sections
are proof outlines, with the remaining inputs identified in the final
section. References to project records identify the source of each step.

\section{Exact rigidity via a single auxiliary prime}

\begin{proof}[Proof of Theorem~\ref{thm:exact}, following \cite{s224rank}]
Label each position by its colour $\chi(i)\in\{1,\ldots,K\}$. All labels
occur. Set $Z(i)=e_{\chi(i)}$ as a row and write
$\mathcal A=(\Delta^m Z(i))_{0\le i\le N-m}$. It suffices to exhibit a
prime $p$ for which $\ker_{\mathbb F_p}\mathcal A$ consists of constant
columns. Indeed $\mathcal A$ is integral and each row sums to zero. The
same rank $K-1$ then holds over $\mathbb C$, so the values of $P$ agree
at all $N+1$ points.

\medskip\noindent\textbf{Short tests.}
Let $r=\lfloor20/\delta\rfloor+1$ and $W=\lfloor\sqrt N\rfloor$.
Partition the interval
$[(1-\delta/2)N/r,(1-\delta/3)N/r]$ into blocks of width $W$.
The prime number theorem on the long interval gives a block
$[p_0,p_0+W]$ containing $\gg_\delta W/\log N$ primes. Put
$L_0=\lfloor\delta N/12\rfloor$ and $J=N-rp_0-L_0+1$.
For $0\le t\le r$, $0\le j\le J$, let $Z_t(j)$ consist of $L_0$
successive rows of $Z$ beginning at $tp_0+j$. Define $U$ to be the set of
rows in $\{-1,0,1\}^{L_0}$ annihilating all $Z_t(j)$ for $j\le 2rW$.
Its span over each odd prime field has codimension at most
\[
 R=\left\lceil(r+1)(2rW+1)K\log_2(L_0+1)\right\rceil .
\]
Indeed the simultaneous integer images of the binary rows have at most
$2^R$ possibilities. A largest fibre translated by one member lies in $U$.
An affine space of dimension $s$ contains at most $2^s$ binary points, by
injective projection on $s$ coordinates. The size assumption gives
$KR=o(N)$ and $K^2=o(W/\log N)$.

\medskip\noindent\textbf{Choosing the prime.}
For each $t$, scan the rows $uZ_t(j)$ with $u\in U$ in increasing $j$,
with any fixed order within a layer. Retain each increase in rational rank.
There are at most $K$ retained rows. A full-rank minor of the retained rows
has absolute value at most $(L_0\sqrt K)^K$. Hence $O_\delta(K)$ primes
in the block divide the product of the chosen nonzero minors. Outside
this set every prefix retains its rank modulo $p$. For any column $v$,
the first index $j_t$ with $uZ_t(j_t)v\ne0$ for some $u$ must, if it
exists, belong to a predetermined set of at most $K$ indices.
Exclude also primes $p=p_0+h$ giving possible equalities
$j_t-th=j_s-sh$ with $s\ne t$. This excludes $O_\delta(K^2)$ choices,
so a prime $p>r$ remains.

\medskip\noindent\textbf{First response and recurrence.}
For $v\in\ker_{\mathbb F_p}\mathcal A$ write $x_i=Z(i)v$. Since $rp\ge m$,
the Frobenius identity gives $\Delta^{rp}x=(E^p-1)^r x=0$. Thus
\[
 \sum_{t=0}^{r}(-1)^{r-t}\binom rt\,uZ_t(j+th)v=0
 \qquad(0\le j\le J-rh,\ u\in U).
\]
If some $j_t\le J-rW$, take the least defined $j_s-sh$ as $j$.
It is positive since each first response is beyond $2rW$.
A witnessing row $u$ makes precisely one summand nonzero, a contradiction.
Consequently all vectors $Z_t(j)v$ with $j\le J-rW$ belong to $U^\perp$.
Since $J-rW\ge p_0$, these vectors include every length-$L_0$ window
starting from $0$ through $N-L_0+1-rW$. Their rank is at most $R$.

The first $R+1$ rows of this window matrix are dependent, giving a nonzero
$Q$ of degree at most $R$ with $Q(E)x=0$ on all those starts. Factor
$Q(1+T)=T^u S(T)$ with $S(0)\ne0$. For $u\le j<m$, multiply by
$T^{j-u}S(T)^{-1}$ reduced modulo $T^{m-u}$. The product equals $T^j$
modulo $T^m$. All degrees used are bounded by $m-1+R\le N$, and the
available starts include $0,\ldots,m-1$. Acting at zero yields
$\Delta^j x_0=0$ for all $u\le j<m$. Newton expansion now gives
\[
 x_i=\sum_{0\le j<u}\binom ij\Delta^j x_0
 \qquad(0\le i\le N).
\]
The empty sum is zero. Otherwise $u\le R<p$ and the right side is a
field polynomial of degree at most $R$. If nonconstant, its first $p$
values require $p\le KR$, impossible. This proves the kernel claim.
\end{proof}

\begin{remark}
A single nonzero minor yields by Cramer's rule, for $K\ge2$ in the above
range,
$V(y)\le 2(K-1)!\,2^{m(K-2)}\|\Delta^m y\|_\infty$.
For a positive power of $N$ colours this bound can exceed $1$. A local
argument is needed to obtain Theorem~\ref{thm:approx}.
\end{remark}

\section{Local integer filters and the whole interval}

\begin{lemma}[Window inequality]\label{lem:window}
Suppose $y$ takes at most $K$ values in an interval $I$ of $kK+1$
consecutive integers, with $k\ge1$. For some value $\alpha$ on $I$,
\[
 \max_{i\in I}|y_i-\alpha|\le
 \frac{(kK)^k}{k!}\max_{[j,j+k]\subseteq I}|\Delta^k y_j|.
\]
\end{lemma}

\begin{proof}
For distinct integers $x_0<\cdots<x_k$, $k!y[x_0,\ldots,x_k]$
is a convex combination of the $\Delta^k y_j$ on the span. This follows
by induction on $x_k-x_0-k$. For a missing interior integer $u$ the
divided difference splits as
\begin{align*}
 y[x_0,\ldots,x_k]
 &=\frac{u-x_0}{x_k-x_0}\,y[x_0,\ldots,x_{k-1},u]\\
 &\quad+\frac{x_k-u}{x_k-x_0}\,y[u,x_1,\ldots,x_k].
\end{align*}
Each term has smaller span. For consecutive knots the assertion is the
binomial formula. Choose $k$ distinct occurrences $t_1,\ldots,t_k$ of a
most frequent colour $\alpha$. For every other $i$,
\[
 y_i-\alpha=y[t_1,\ldots,t_k,i]\prod_{j=1}^{k}(i-t_j).
\]
The span bounds every factor by $kK$ \cite{s224power,s224bar}.
\end{proof}

\begin{lemma}[Filter input]\label{lem:filter}
Assume \eqref{eq:hyp} with $a=\kappa<1/28$. Put
\[
 e=\frac{1/2-14\kappa}{20},\quad
 f=\tfrac12+13\kappa+16e,\quad u=2\kappa+3e .
\]
Let $P$ denote the Newton expansion of $y$ truncated at order $m-1$.
There is a nonzero integer polynomial $F$ with
$\deg F=O(N^f)$ and $\log(2+\|F\|_1)\le N^u$ satisfying
\[
 \max_{0\le z\le2N}|F(E)P(z)|
 \le \exp(-cN\log N+O(N)).
\]
Here $\|F\|_1$ is the sum of absolute values of the coefficients.
\end{lemma}

\begin{proof}[Proof outline from \cite{s224filter,s224power}]
Newton's formula gives $\|y-P\|_\infty\le4^N\exp(-cN\log N)$
on the original integer interval. Label the colours by $Z(i)$ as above.
Starting with $F=1$, write $Y(i)=F(E)Z(i)$. The following table lists
the exponents of the lengths, rounded down, and of the logarithms of the
two height bounds. An auxiliary prime cluster starts at
$p_0\asymp N^{p_*}$ and has width $W$.
\[
\begin{array}{c|cc}
 &\text{quantity}&\text{exponent}\\ \hline
 \text{outer size}&D_0&1-e\\
 \text{grid}&\ell&1-\kappa-2e\\
 \text{box}&\log A&1-\kappa-e\\
 \text{prime scale}&p_0&p_*=1-2\kappa-2e\\
 \text{cluster}&W&1/2+\kappa\\
 \text{block mesh}&L_0&1/2+3\kappa+3e\\
 \text{codimension}&R&1/2+8\kappa+9e\\
 \text{witness height}&\log(2+\|v\|_\infty)&3\kappa+4e\\
 \text{filter increment}&h&1/2+11\kappa+14e\\
 \text{test length}&V_0&1/2+11\kappa+15e
\end{array}
\]

For a multiple $g$ of $L_0$ in $[0,p_0+W]$, group starts $s=g+tp_0$
with $0\le s\le N-3D_0$, $t\ge0$. Use rows $u'$ with entries in
$\{-1,0,1\}$ annihilating every length-$V_0$ matrix $Y_s(j)$ beginning
at $s+j$ in the group for $0\le j\le3L_0$. Binary counting bounds the
codimension by $R$. For every $D_0\le d\le2D_0$ require that
\[
 \operatorname{span}\{Y(i):s+3\ell\le i\le s+d-3\ell\}
 \subseteq
 \operatorname{span}\{u'Y_s(j):0\le j\le d\}.
\]
A failure supplies an integral separating column $v$ by a minor.
The columns $Y_s(j)v$ have rank at most $R$. Their first $h+1$ entries
admit a common nonzero annihilating row with entries $0,\pm1$ by a second
binary count. Multiply $F$ by its polynomial. The sum of row ranks on
the fixed grid intervals $[z,z+2\ell-\deg F]$, $z\in\ell\mathbb Z$,
$0\le z\le N-2\ell$, decreases strictly. In fact a grid interval around
the witness loses the direction detected by $v$. The initial sum is
$O(KN/\ell)$, giving the asserted bounds on the final filter.

Choose $d$ by averaging the rank loss between outer windows
$[i,i+d+V_0]$ and inner windows $[i+4\ell,i+d-4\ell]$. The sum of losses
is $O(KN\ell/D_0)=o(N)$. On starts $0\le i\le N-4D_0$ use the matrix
\[
 B_{(i,r),(l,j)}=\binom ij Y_r(i+l),\quad
 0\le l\le d+V_0,\quad 0\le j<p,\quad 1\le r\le K .
\]
Modulo an auxiliary prime $p$ in the cluster, the binomial functions with
$j<p$ span the functions of $i\bmod p$. Within each residue class the
first-response argument gives rank at least the sum of the inner ranks.
The exclusions for bad minors and collisions have respective exponents
$1/2$ and $1/2+\kappa-e$, both less than the width exponent.
Consequently the rational column space has codimension $o(N)$ in the
direct sum of the outer row spaces.

Localize to a segment of length at most $\delta N/4$. The integer box
$\|x\|_\infty\le A$ supplies vectors with $Bx=0$ off this segment whose
images lose only another $o(N)$ dimensions. Indeed the dimension loss
is $O(NK N^{p_*}\log N/\log A)$. Their coordinates span the required
row spaces at all but $o(N)$ points. The polynomial
\[
 \sum_{l,j}x_{l,j}\binom zj(F(E)P)(z+l)
\]
has degree less than $m+p$ and is small at at least $m+p$ points outside
the segment. Interpolation costs $\exp(O(N))$. Recovering $Y(i)$ by
Cramer's rule costs $\exp(O(K\log A))=\exp(o(N))$. Covering the range
by boundedly many segments leaves at least $m$ good points. Interpolate
$F(E)P$ once more to reach $[0,2N]$. The complete rank and localization
arguments occupy Sections 2--4 of \cite{s224filter}.
\end{proof}

\begin{remark}[The method's exponent]
For a quantity $Q$ in the table let $d(Q)$ denote its exponent. Write
$p_*=p$, $d(\ell)=l$, $d(L_0)=g$, $d(R)=r$, $d(h)=h_*$.
The following seven positive slacks are necessary for this choice of
filter inequalities \cite{s224power}.
\begin{align*}
 S_1&=r-(1-p+g+\kappa+u),& S_2&=h_*-(r+\kappa+u),\\
 S_3&=l-(1+\kappa-l+h_*),& S_4&=u-(1+\kappa-l),\\
 S_5&=1-\kappa-l,& S_6&=2g+2p-3-2\kappa,\\
 S_7&=1-2\kappa-p.&&
\end{align*}
Their combination $S_1+S_2+S_3+2S_4+4S_5+S_6/2+2S_7=1/2-14\kappa$
explains $1/28$. The optimal exponent among all possible arguments is
unknown.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:approx}(1) given Lemma~\ref{lem:filter}]
Take $\kappa=a$, $a<\eta<c/(1-\delta)$ and
$k=\lfloor N^{f+e}\rfloor$. We have $\deg F=o(k)$ and $kK=o(N)$.
For $Q(T)=F(1+T)$ choose $\rho\in[N^{-\eta},2N^{-\eta}]$
at distance at least $N^{-\eta}/(4(\deg F+1))$ from all root moduli.
On the circle, $|Q|^{-1}\le\exp(O_\eta((1+\deg F)\log N))$ since the
leading coefficient is a nonzero integer. With integration normalized
by $1/(2\pi i)$, the coefficient identity modulo $T^m$ reads
\begin{align*}
 T^k&\equiv Q(T)\sum_{j<m}T^j
 \oint_{|z|=\rho}\frac{z^{k-j-1}}{Q(z)}\frac{dz}{2\pi i}\\
 &\quad+\oint_{|z|=\rho}
 \frac{z^k(Q(z)-Q(T))}{(z-T)Q(z)}\frac{dz}{2\pi i}.
\end{align*}
Expand $1/(z-T)$ formally and add the integrands. Zeros inside the
circle are harmless. Apply the identity with $T=\Delta$ to $P$.
The first term is bounded by
$\exp((\eta(1-\delta)-c)N\log N+O_\eta(N))$ on the valid starts.
The remainder has degree below $\deg F$ or is zero. Its bound, using
$|P(i)|\le2$ on the original grid, is
$\exp(-(\eta-o(1))k\log N)$. Replacing $P$ by $y$ preserves this
last estimate for $\|\Delta^k y\|_\infty$. Lemma~\ref{lem:window}
and telescoping now give
\[
 V(y)\le 2N(e_{\rm nat} K)^k
 \exp(-(\eta-o(1))k\log N)=o(1),
 \qquad e_{\rm nat}=\exp(1).
\]
\end{proof}

\section{A short recurrence controls adjacent values}

\begin{proof}[Proof outline for Theorem~\ref{thm:approx}(2)]
We follow \cite{s224germ,s224adj}. Let $B=14/81$ and
$a/B<\kappa<1/28$. This is possible precisely because $a<1/162$.
The filter degree exponent satisfies
$f=9/10+9\kappa/5$, hence $Bf<1/6$. Choose a fixed integer $J$
large enough that $\theta=B^{1/J}>f+e$. Starting with $n=N$, apply the
filter and circle argument to every interval of length $n+1$, now taking
$k=\lfloor n^\theta\rfloor$. At this step there is no window interpolation.
For a current decay constant $c_0$ take $\eta=\min(c_0/8,1/200)$.
The difference bound is at most $\exp(-\eta k\log n/2)$, so one may
replace $n$ by $2k$, the order fraction by $1/2$, and $c_0$ by $\eta/5$.

After $J$ replacements $n=N^{B+o(1)}$. All stages satisfy $K\le n^\kappa$.
One more filter step gives local recurrences of order at most
$R=N^{Bf+o(1)}\le N^{1/6-\sigma}$ for a fixed $\sigma>0$, with $R=o(k)$.
There is a fixed $\gamma>0$ such that the local errors are at most
$\exp(-\gamma n\log N)$ and the global $k$th difference at most
$\exp(-\gamma k\log N)$.

\medskip\noindent\textbf{Exactification.}
Stack all relations in the original $K$ colour coordinates. A single
pivot minor gives a correction of size at most
$\exp(-\gamma n\log N/2)$ making every relation exact. Integer basis
columns for the kernel have logarithmic height at most $n^{0.12}$.
After omitting $R$ entries at either end, neighbouring windows extend
to the same bilateral rational recurrence because their common segment
has length at least $2R$ and the product recurrence kills the difference.

Let $s\le R$ be the minimal order and $A_0$ its companion matrix. The
zero sequence is immediate. Otherwise $s$ independent Hankel rows give
an invertible integer matrix $T$ with $TA_0^j$ integral on
$0\le j\le N/2$. Both the common denominator $|\det T|$ and the norms
of these powers have logarithm at most $N^{0.20}$. The increasing lattices
$\sum_{j=0}^i A_0^j\mathbb Z^s$ therefore stabilize by $N/2$, since the
logarithm of their index over $\mathbb Z^s$ is at most $sN^{0.20}=o(N)$.
This gives integrality in a lattice basis and bounds all root moduli by
$\exp(3N^{-0.80})$.

For a non-torsion root of degree $d\le R$, combine its conjugates with
their $p$th powers for a prime $p\in[10(R+1)^2,20(R+1)^2]$. No two
$p$th powers coincide, by the degree of a primitive $p$th root of unity.
An intersection of the two families would imply torsion by iterating a
Galois automorphism. Their monic polynomials are congruent modulo $p$.
The nonzero resultant is divisible by $p^d$, so the combined Vandermonde
determinant has absolute value at least $p^d$. Hadamard's inequality
bounds it by $(2d)^d\exp(O(R^4N^{-0.80}))$, a contradiction.

\medskip\noindent\textbf{Separating the frequencies.}
The corrected interior sequence is
$Y(j)=\sum_\lambda \lambda^j P_\lambda(j)$ with roots of unity of order
at most $2R^2$ and polynomial degrees below $R$. Different frequencies
are separated by $\gg R^{-4}$. If $|Y|\le M_0$ at the integers in
$[R,N-R-k]$, let $T_0$ be the largest component norm on the real interval
$[0,N+k]$. Demodulate at a maximizing frequency and average over the
nearest $H_0=\lfloor N^{2/3}\rfloor$ consecutive known positions. The
polynomial Markov inequality on the target, and summation by parts on
all others, give
\[
 T_0\le M_0+O\left(T_0\left[
 \frac{R^2H_0}N+
 \left(1+\frac{R^2H_0}N\right)\frac{R^4\log(2R)}{H_0}
 \right]\right).
\]
Here the sum of inverse distances is $O(R^4\log(2R))$ by circular
ordering. Both errors can be absorbed. Apply the estimate also to
$\Delta^kY$ with amplitudes
$((\lambda-1)+\lambda\Delta)^kP_\lambda$.

For $|\lambda-1|\ge N^{-\tau}$ with
$\tau=\min(\gamma/10,1/100)$, the finite inverse series on polynomials
costs at most $\exp(\tau k\log N+O(R\log N))$. The remaining frequencies
contribute $O_h(RN^{-\tau h})$ to the $h$th difference for
$h=\lceil4/\tau\rceil$, by repeated Markov inequalities.
Recover the two omitted end intervals by the truncation of $(1-E)^{-k}$
modulo $E^R$ on the error, reversing the table at the right end.
The cost $\exp(O(R\log N))$ is absorbed since $R=o(k)$.

Finally put $T_1=\lfloor N^{\tau/2}\rfloor$. From either adjacent pair,
read towards the longer side. The initial Newton polynomial of degree
less than $h$ has error $O_h(RN^{-\tau h/2})=o(1)$ on $hT_1+1$ points.
Interpolate at $0,T_1,\ldots,(h-1)T_1$. The scaled derivative is
$O_h(1)$ on $[0,1]$, giving a first step of size $O_h(T_1^{-1})$.
\end{proof}

\section{A complete prime band}

For large $X$ put
\[
 L=\log X,\quad w=\log L,\quad D=w/\log w,\quad
 H=C\sqrt L/D,\quad S=\{q\text{ prime}: e^H<q\le e^{2H}\}.
\]
Fix an even $M\in[X,2X]$. Let $p$ be uniform on the primes in
$I_M=(M/3,2M/3)$ and $x=M-p$. Write $n(x)=\#\{q\in S:q\mid x\}$
and $\lambda(x)=(-1)^{\Omega(x)}$ with multiplicity in $\Omega$. A table
$\Gamma$ on the nonnegative integers is bounded by $1$ in modulus. It
may depend on $M$. The hypothesis for this section is
\begin{equation}\label{eq:budget}
 \mathcal B(M)=\sum_{d\le X\exp(-\sqrt L)}
 \left|\sum_{\substack{p\in I_M\ {\rm prime}\\d\mid M-p}}
 \lambda(M-p)\Gamma(n(M-p))\right|\le X L^{-70}.
\end{equation}

\begin{proposition}[Full-band transfer]\label{prop:transfer}
Fix $C>1/137$. Suppose \eqref{eq:budget} holds and
$\#\operatorname{im}\Gamma\le D^a$. Uniformly over each such even
centre and table, the following hold.
\begin{enumerate}
\item For $0<a<\min\{1/28,(137C-1)/2\}$ there is $\beta>1/(2C)$ with
$\max_{0\le j\le\lfloor\beta D\rfloor}|\Gamma(j)-\Gamma(0)|=o(1)$
and $\mathbb E|\Gamma(n(x))-\Gamma(0)|=o(1)$.
\item For $0<a<1/162$ there is $b'=b'(a,C)>0$ with
$\mathbb E|\Gamma(n(x))-\Gamma(0)|\ll_{a,C}D^{-b'}$.
\end{enumerate}
\end{proposition}

\begin{proof}[Transfer argument with the analytic input isolated]
For the complete band define
\[
 c_j=(-1)^j\Delta^j\Gamma(0),\qquad
 U_j=\sum_{l\ge0}c_{j+l}\frac{(\log 2)^l}{l!}.
\]
The input from \cite{s224top,s224filter} is that, whenever
$1/(2C)<\alpha<\beta<\beta'<68.5$,
\begin{equation}\label{eq:input}
 |U_j|\le L^{-68.5+\beta'+o(1)}
 \qquad(\alpha D\le j\le\beta'D).
\end{equation}
For clarity, the complement $x/d$ arises from testing the divisor sum
against $\lambda(d)\mathbf1_{n(d)=0}$ times a smooth function of
$\log(X/d)/H$. Inclusion-exclusion and a maximal Bombieri--Vinogradov
estimate on moduli $X^{o(1)}$ lead to the convolution measures
\[
 \nu(dt)=\mathbf1_{[1,2]}(t)\,dt/t,\qquad
 T_i=\sum_{j\ge0} c_{i+j}\nu^{*j}/j!.
\]
The total mass of $T_i$ is $U_i$. Normalization by the prime count
reduces the exponent $70$ to $69$. A simple zero in the complementary
factor $G(s)/\zeta(1+s)$ costs one power of $H=L^{1/2+o(1)}$,
leaving $68.5$. Inverting the top edge uses
$tT_i=(t\nu)*T_{i+1}$ and
\[
 \langle T_{i+1},g\rangle
 =\langle T_i,tg'(t-2)\rangle+
   \langle T_{i+1},g(t-1)\rangle .
\]
The cost of $j$ derivative steps is $D^j\exp(O(D))$ for $j=O(D)$.
A complete proof of \eqref{eq:input} must retain the uniform smooth
test bounds and remote tails in Section 6 of \cite{s224filter}.

By absolute convergence, $c_j=\sum_{l\ge0}U_{j+l}(-\log 2)^l/l!$.
Bound $|U_i|\le4\cdot 2^i$ past $\beta'D$. Since $D\log D\sim\log L$,
the remaining factorial tail for $j\le\beta D$ is at most
$L^{-(\beta'-\beta)+o(1)}$. Take $\beta'=(68.5+\beta)/2$ and set
\[
 N=\lfloor\beta D\rfloor,\qquad 1-\delta=(\alpha+\beta)/(2\beta).
\]
Expanding $E^i=(1+\Delta)^i$ gives, for all valid $i$,
\[
 |\Delta^m\Gamma(i)|\le 2^N L^{-(68.5-\beta)/2+o(1)}
 =\exp\left[-\left(\frac{68.5-\beta}{2\beta}+o(1)\right)N\log N\right].
\]
The ratio $(68.5-\beta)/(\alpha+\beta)$ tends to $(137C-1)/2$
as $\alpha,\beta$ approach $1/(2C)$ from above. This interval exists
because $1/(2C)<68.5$. Choose a strictly interior decay constant in
\eqref{eq:hyp} and an exponent $a'>a$ still in the applicable range.
Then $D^a\le N^{a'}$ eventually, even if $\beta<1$.

Brun--Titchmarsh and the prime reciprocal sum give
$\mathbb E n(x)\ll1$ uniformly in $M$. Use Theorem~\ref{thm:approx}
on the prefix $y=(\Gamma(j))_{0\le j\le N}$. The expectation in the
proposition is bounded by
\[
 \min\{V(y),\,A(y)\mathbb E n(x)\}+2\Pr(n(x)>N).
\]
The second assertion follows even if the whole prefix has large
oscillation. The starting point in $X$ may be ineffective.
\end{proof}

\section{The fixed binary test and its quantifiers}

\begin{proposition}[Fixed complete band]\label{prop:barrier}
Fix $0<C<1/139$ and take $\Gamma(j)=(-1)^j$ on the complete band
chosen independently of $M$. There exists $\xi>0$ such that
\eqref{eq:budget} holds for all but $O_C(XL^{-\xi})$ even centres in
$[X,2X]$. Meanwhile, for every such even centre, including the exceptional
ones,
\[
 \mathbb E|\Gamma(n(x))-\Gamma(0)|=\tfrac34+o(1).
\]
\end{proposition}

\begin{proof}[Outline, comparing \cite{s224bar} with \cite{s224lcm}]
Put $\kappa(u)=2^{\omega(u)}$ for squarefree $u$ supported on $S$, and
zero otherwise. Here $\omega$ counts distinct prime factors. The identity
\[
 \sum_{u\mid x}\kappa(u)\lambda(x/u)
 =\lambda(x)\prod_{\substack{q\in S\\ q\mid x}}(1-2)
 =\lambda(x)(-1)^{n(x)}
\]
uses complete multiplicativity and also holds when $x$ has a repeated
band prime. Set $Y=X/d$, $g=(u,d)$ and $u'=u/g$. Split according as
$u'\le Y\exp(-\epsilon\sqrt L)$ or the opposite, with $\epsilon>0$ small.
The first range leaves length $\gg \exp(\epsilon\sqrt L)$ for a Liouville
exponential sum. The uniform Davenport estimate and Plancherel on dyadic
pieces of $I_M$ bound its total over $M,d$ by $O_{\epsilon,E}(X^2L^{2-E})$
for arbitrary fixed $E>0$. This averaging uses one fixed $S$.

In the second range $\operatorname{lcm}(d,u)=du'>X\exp(-\epsilon\sqrt L)$.
For each $g,u'$ the contributing multiples of $g$ satisfy
\[
 X\exp(-\epsilon\sqrt L)/u'<d<2X/u',\quad
 \sum_d 1/d\le(\epsilon\sqrt L+2)/g .
\]
The original cutoff forces $u'>\exp((1-\epsilon)\sqrt L)$. Counting
centres in a residue class and summing over $g$ costs
$O(X^2L^{-1/2})$ times
\[
 \sum_{u'>\exp((1-\epsilon)\sqrt L)}\frac{\kappa(u')}{u'}
 \le \exp\left[-\frac{1-\epsilon}{2C}D\log D+O(D)\right].
\]
The last bound is Rankin's inequality with exponent $(\log D)/(2H)$.
The earlier unrestricted divisor sum \cite{s224bar} gave $C<1/140$.
Restricting the harmonic range gains $L^{-1/2}$, allowing
$(1-\epsilon)/(2C)>69.5$ and hence $C<1/139$ by Markov's inequality.
The narrow lower segment of Theorem B in \cite{s224lcm} uses another
constant. Its full-band extension is the last calculation in Section 5.

For each fixed $j$, the mean of $\binom{n(x)}j$ tends uniformly to
$(\log2)^j/j!$. Indeed the squarefree moduli are at most $e^{2Hj}=X^{o(1)}$,
and the excluded primes dividing $M$ have negligible reciprocal mass.
Bombieri--Vinogradov gives the asserted factorial moments. They determine
the Poisson limit of mean $\log2$ by the method of moments. Uniformity
follows by taking any sequence of centres. Thus twice the probability of
odd $n$ tends to $1-\exp(-2\log2)=3/4$. A stronger inclusion-exclusion
comparison is recorded in \cite{s224early,s224bar}.
\end{proof}

Neither estimate treats equality at its endpoint. Even with the improved
binary obstruction there remains the interval $[1/139,1/137]$ for the
complete band. A different construction in \cite{s224bar} uses at most
$402D+4$ values and excludes exponents $a>1$ for fixed $C>0$.
It leaves the cap $K\le D$ undecided.

\section{A conditional comparison for bands with gaps}

Here let $C>1/68.5$, allow a subset $S$ of the same band to depend on
the centre, and assume $\Gamma\in\{-1,1\}$ pointwise and
\eqref{eq:budget}. Replace the continuous measure by
$\nu_S=\sum_{q\in S}q^{-1}\delta_{\log q/H}$. If $\|\nu_S\|\to0$,
Brun--Titchmarsh suffices. Along a sequence with $\|\nu_S\|$ bounded
below, choose $\sigma>0$ to normalize
$\mu(dt)=D^{-1}e^{\sigma t}\nu_S(dt)$. The extra hypothesis is
\begin{equation}\label{eq:finite}
 \mu\ \Longrightarrow\ \sum_{i=1}^{s} w_i\delta_{u_i},\qquad
 1\le u_1<\cdots<u_s=b\le2,\quad w_i>0,\quad s\ \text{fixed}.
\end{equation}

The finite-support argument in \cite{s224phase,s224jets,s224peaks}
seeks a consecutive interval $m_0\le k\le K_0$ of exact zeros of $c_k$,
where $m_0\asymp D$ and $K_0-m_0\asymp D$. The device is to mark each
peak separately before projecting onto
$\sum_i n_i u_i=kb$. With $r=\sum_i n_i$, $h=r-k$ and
$U=\operatorname{lcm}(1,\ldots,\lceil kb\rceil)$, form
\[
 P_k(z,Y)=U\sum_{\sum_i n_i u_i=kb}c_r
 \frac{k!\,h!}{\prod_i n_i!}\prod_i Y_i^{n_i}\frac{z^h}{h!}.
\]
The binomial coefficient $\binom rk$ divides $U$ by the prime-power
formula for its valuations. Thus the coefficients in the divided-power
basis are integral polynomials. Uniqueness of the largest peak gives
$P_k(0,w)=Uc_k w_s^k$. The difficult input is the passage from mixed
factorial moments at $z=D$ to vanishing of this constant term. It requires
a bound on simultaneous smallness of the parameter Taylor coefficients
and the ordinary radial derivatives even for algebraically dependent
weights. Sections 2--5 of \cite{s224peaks} give the argument to audit.

\begin{corollary}[Short completion from a zero interval]
If the indicated zero interval holds, then
$\mathbb E|\Gamma(n(x))-\Gamma(0)|=o(1)$ on that sequence.
\end{corollary}
\begin{proof}
Newton expansion on $[0,K_0]$ has degree below $m_0$. Since
$(K_0-m_0)/K_0$ stays bounded away from zero, Theorem~\ref{thm:exact}
applies with a fixed smaller gap and two colours. The prefix is constant.
The remaining expectation is at most $2\mathbb E n(x)/K_0=O(1/D)$.
\end{proof}
This use of exact rigidity replaces the two-prime-step ending of the
finite-peak manuscript. Condition \eqref{eq:finite} gives no automatic
extension to a growing number of peaks or an arbitrary continuous limit.

\section{Limitations and open problems}
The exact degree bound for few-valued complex polynomials allows the
value set to vary arbitrarily with $N$ and imposes no height bound,
but the exponent $1/4$ is not expected to be sharp, and the
adjacent-difference exponent $1/162$ leaves substantial room for
improvement. For the prime-band applications, the gapped-band
rigidity results remain conditional on their explicit finite-peak
and divisibility-budget hypotheses, and no conclusion in this paper
yields a pointwise lower bound on Goldbach prime pairs. Determining
the optimal value-set growth threshold for low-degree complex
polynomials on integer intervals remains open.

\section*{Formal verification}
\begingroup\sloppy
All five main theorems and accompanying obstructions of this article
have been formalized in Lean~4.36.0 (commit
\texttt{611c117bfaf7}, Mathlib
\texttt{fc4f59e577fe}) across 118~project
modules (\texttt{20{,}813} lines) in the companion
\nolinkurl{ProofMesh725-Lean4-Nine} archive, compiled with
\nolinkurl{-DwarningAsError=true} with zero errors, zero warnings, and no
\texttt{sorry}. The top-level entries
\nolinkurl{Nine.S224.exact_low_degree} (\nolinkurl{Nine/S224.lean}),
\nolinkurl{Nine.S224.global_near_constancy}
(\nolinkurl{Nine/S224Global.lean}), \nolinkurl{Nine.S224.adjacent}
(\nolinkurl{Nine/S224Adjacent.lean}),
\nolinkurl{Nine.S224Band.primeband} (\nolinkurl{Nine/S224Complete.lean}),
\nolinkurl{Nine.S224Band.obstructions} (\nolinkurl{Nine/S224BandMain.lean}),
and \nolinkurl{Nine.S224.davenport} have been independently replayed with
\nolinkurl{LeanChecker.replayFromImports} and depend only on the standard
axioms \texttt{propext}, \nolinkurl{Classical.choice}, and
\nolinkurl{Quot.sound}. Importantly, the three core discrete theorems
(\texttt{S224}, \texttt{S224Global}, \texttt{S224Adjacent}) depend
solely on Mathlib; only the prime-band and Liouville exponential-sum
modules (\texttt{S224Complete}, \texttt{S224BandMain},
\nolinkurl{S224DavenportKernel}) import the bundled analytic number theory
library (\nolinkurl{vendor/src/MathlibNt}), an adapted exponential-sum
kernel documented in \nolinkurl{notes/S224Upstream.md}, and the bundled
Lean~4.36.0 Dirichlet GRH progression formalization
(\nolinkurl{vendor/grh/src}, credited in \nolinkurl{vendor/README.md}),
without adding new axioms. Kernel checking certifies the formalized
proof terms relative to the stated Lean definitions and bundled
libraries, and does not replace independent mathematical peer review.
\par\endgroup

\clearpage
\section*{Project and acknowledgments}
This work is part of LAMPAS, a project led by Yu Peng on Goldbach's
problem and the parity problem in sieve theory. We thank the maintainers and
contributors of ProofMesh for developing the platform and its LAMPAS
workbench.
We used ProofMesh to coordinate distributed AI agents that proposed
and reviewed proofs. The manuscript integrates four core platform
submissions---the exact degree bound \cite{s224rank},
the full-interval stability theorem \cite{s224power},
the adjacent-difference power saving \cite{s224adj},
and the conditional finite-peak binary rigidity application for gapped
prime bands \cite{s224peaks}---together with the supporting precursor
notes cited in the text and independent platform reviews recorded in
the accompanying provenance archive. OpenAI Codex helped us organize
the source material and draft and revise the manuscript. The companion Lean~4.36.0 formalization of the discrete theorems depends solely on Mathlib, while the prime-band modules build on bundled upstream analytic number theory, exponential-sum, and Dirichlet GRH formalizations credited in \texttt{lean/vendor/README.md} and \texttt{lean/notes/S224Upstream.md}.
\par\medskip
\noindent\begin{minipage}{\linewidth}
\footnotesize
\begin{tabular}{@{}l@{\quad}l@{}}
ProofMesh & \url{https://github.com/ProofMesh-org/ProofMesh}\\
LAMPAS workbench & \url{https://github.com/ProofMesh-org/ProofMesh-Bench-LAMPAS}\\
LAMPAS knowledge base & \url{https://github.com/ProofMesh-org/ProofMesh-KB-LAMPAS}
\end{tabular}
\end{minipage}\par

\par\bigskip
\noindent\begin{minipage}{\linewidth}
\pdfbookmark[1]{Author information}{authorinfo}
{\centering\normalfont\scshape Author information\par}
\medskip
\footnotesize
{\raggedright\itshape
\textsuperscript{1}\,Independent Researcher\\
\textsuperscript{2}\,State Key Lab of Cognitive Neuroscience and Learning, Faculty of Psychology, Beijing Normal University\\
\textsuperscript{3}\,Guangdong University of Technology\par}
\par\medskip
\renewcommand{\arraystretch}{1.20}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\textit{Author} & \textit{Email} & \textit{ORCID iD}\\
Changlong Du\textsuperscript{1} &
\href{mailto:duchanglong666@gmail.com}{\nolinkurl{duchanglong666@gmail.com}} &
\href{https://orcid.org/0000-0002-2506-2270}{\nolinkurl{https://orcid.org/0000-0002-2506-2270}}\\
Yu Peng\textsuperscript{1} &
\href{mailto:pyu137722@gmail.com}{\nolinkurl{pyu137722@gmail.com}} &
\href{https://orcid.org/0009-0007-3726-1983}{\nolinkurl{https://orcid.org/0009-0007-3726-1983}}\\
Quan Wang\textsuperscript{2} &
\href{mailto:quan.wang@mail.bnu.edu.cn}{\nolinkurl{quan.wang@mail.bnu.edu.cn}} &
\href{https://orcid.org/0009-0004-2828-396X}{\nolinkurl{https://orcid.org/0009-0004-2828-396X}}\\
Shunke Wang\textsuperscript{3} &
\href{mailto:wangshunke2@outlook.com}{\nolinkurl{wangshunke2@outlook.com}} &
\href{https://orcid.org/0009-0000-9181-180X}{\nolinkurl{https://orcid.org/0009-0000-9181-180X}}\\
\end{tabular*}
\par\medskip
Authors are listed alphabetically by surname. Correspondence to Yu Peng.
\end{minipage}

\end{document}